\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\obs}{\mathrm{obs}}
\newcommand{\cU}{\mathcal U}
\newcommand{\cD}{\mathcal D}

\newcommand{\cB}{\mathcal B}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle#1|}
\newcommand{\SW}{\mathsf S}

\newcommand{\LT}{\mathsf{L}}
\usepackage{tikz}

\newcommand{\Herm}{\operatorname{Herm}}

\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Coherent Routing and Local Tomography},pdfsubject={QR23 v2. Optimal recovery and the size of the reference},pdfdisplaydoctitle=true}
\title{\vspace{-1.6em}\bfseries Coherent Routing and Local Tomography\\[.15em]{\large Optimal recovery and the size of the reference}}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.1em}
\begin{abstract}
We ask how large a reference is needed to test recovery of a coherently controlled permutation. A single device is calibrated on basis instructions with idle partners. A decoder may use its entire visible output. In a class of finite-dimensional causal theories with separating elementary circuits, a calibrated pair interaction and joint recurrence of three pair marginals, failure of local tomography turns the routing problem into a measurement disturbance problem. We solve the weighted calibration tradeoff by a scalar equation and derive an exact optimization for every finite reference dimension. For $m$ distinct routes, a reference of dimension $m-1$ gives the same optimal recovery error as the diamond test for every nonempty closed calibration set that allows coordinatewise decreases. This dimension is necessary in the worst case even for positive weighted budgets. For positive weights we characterize equality at each budget by squared overlaps. These are statements about the minimum over devices and decoders. When local tomography fails, one idle partner at exact calibration rules out visible program interference even without recurrence.
\end{abstract}

\section{Introduction}
Consider two input sites and a two-level instruction. On the first instruction the sites should stay in place. On the second they should exchange positions. On identical pure blanks ordinary quantum mechanics allows the instruction to retain its full phase. To check the routes, one should also be able to put a partner of an input outside the apparatus and ask where its correlations went.

A site can look blank and still have a measurable relation to another site when local measurements fail to determine joint states. Under the hypotheses below, these relations allow a marked-input experiment that estimates the route and reproduces the entire visible channel when the estimate is ignored. The experiment uses fresh inputs and storage. It does not require a route label to be readable from the original output. The result is a single completely positive decomposition valid for all visible inputs. We need continuous contact dynamics only through three sites. At exact calibration we can dispense with recurrence by using a positive calculation on just one tested pair.

\paragraph{Which error should a recovery test detect?}
Suppose one of two routes is used nine times as often as the other. For perfect visible recovery the required average calibration allowance falls from $1/2$ under equal weights to $1/10$. One may always use the more frequent physical route and correct the visible data later. At intermediate errors Proposition~\ref{prop:root} gives the best allocation for any positive weights and an entangled input that witnesses the lower bound against every admissible device and decoder.

With a smaller test reference the worst input can still depend on the device and decoder. Does the \emph{optimized} error change? For three routes it can already change when the reference is omitted. We reduce the problem at every reference dimension to two nonnegative matrices and a maximization over vectors of that dimension (Proposition~\ref{prop:finite}). For weighted calibration, Theorem~\ref{th:ref} characterizes equality with the diamond optimum by feasible overlaps of unit vectors. It gives a sharp worst-case dimension $m-1$ independent of the data size. Corollary~\ref{cor:all} extends sufficiency to general budgets. The reference for this test is separate from the idle partners used to calibrate the device.

\paragraph{Relation to previous work.}
Lee and Selby \cite[Definition~12 and Theorem~2]{lee} derive reversible control under causality, purification and strong symmetry. Abbott et al.\ \cite[Eq.~(5)]{abbott} explain the implementation dependence of coherent control. Erba and Perinotti \cite{ep} study a composition rule with latent degrees of freedom between systems. Here we impose no such composition rule. Our apparatus need not be reversible, but the same transformation must pass calibration on physical correlations and the recovery test on visible inputs. Local discriminability and general information--disturbance principles can come apart \cite[Proposition~10]{dpt}. In real quantum theory, for example, a controlled swap is orthogonal and coherent on identical blanks even though $Y\otimes Y$ is invisible to products of real local effects, where $Y$ is the imaginary Pauli matrix.

The two-path curve is familiar from interference and path information \cite{englert,renes}. The symmetric frontier agrees with Hashagen and Wolf \cite[Theorem~4 and Corollary~3]{hw}, including their result for maximum state trace distance. Their permutation symmetry does not extend to general weights. Related success probabilities occur in duality games \cite[Theorem~2]{bagan} and in discrimination under a vacuum constraint \cite[Eq.~(7)]{ppt}. Section~\ref{sec:weighted} makes the latter connection explicit for arbitrary priors.

The replacement test of \cite[Lemma~8]{qr13} uses a matched flag. A three-reading test at unbounded widths appears in \cite[Theorem~69.5]{unified}. The one-partner obstruction and the uniform curve are from \cite[69.285--69.288]{unified}. The fixed-data criterion, the column geometry and the separate-tolerance formula in Section~\ref{sec:geom} rederive and adapt \cite[69.289--69.290]{unified}. For noisy routing we use simultaneous return of pair marginals in place of reversibility on the triple, via \cite{qr21,qr22}. We do not need a strict separation of these hypotheses. The weighted variational problem follows from the angle formula. Our focus is its scalar solution and common test, and the dependence of the optimum on reference size.

\section{The experiment and the main statements}\label{sec:system}
\subsection{Local hypotheses}
A site is one copy of a system $A$. We use the causal operational conventions of \cite[Section~2]{qr21}. A register of $n$ sites has a proper state cone spanning a finite-dimensional real vector space $V_n$, a unique deterministic effect $u_n$ and a compact normalized base $\Omega_n$. All normalized states are available as preparations. Physical effects separate states. A branch includes its specified action beside every untouched reference. An instrument is a jointly allowed finite list of linear branches. Each is positive on every idle extension and their sum preserves normalization there. These conditions alone need not make a list available. Branch mass is probability. We allow independent composition, permutations, the trivial register, discard, classical randomization, conditioning and coarse graining. Sequential and parallel composition are bilinear and obey interchange. Independent preparations and readings have product probabilities. Deterministic effects multiply. We assume that two perfectly distinguishable states exist on some register. No unrestricted-effect axiom is used.

Let $V=V_1$ with $\dim V>1$, and let $u=u_1$. Independent insertion and product statistics give maps
\[
 i_n:V^{\otimes n}\longrightarrow V_n,\qquad
 \pi_n:V_n\longrightarrow V^{\otimes n},\qquad \pi_ni_n=I.
\]
Product effects span the dual of the tensor product, so these statistics determine the second map. Call $\pi_nz$ the visible part of $z$. Local tomography ($\LT$) means injectivity of every $\pi_n$.

\paragraph{Forward dynamics and calibration ($\mathsf F_3$).}
One family of actual two-site channels $T_t$ forms a continuous semigroup from identity on the isolated pair, mapping its normalized base onto itself at every $t\ge0$. Its placements on the full triple form continuous forward semigroups from identity. Write $L$ for the isolated generator. We include the following two tests in $\mathsf F_3$.
\begin{enumerate}
\item For $p\in\Omega_1$ the maps on $\ker u$ given by
\[
 x\longmapsto(\id\otimes u)\pi_2Li_2(x\otimes p),\qquad
 x\longmapsto(u\otimes\id)\pi_2Li_2(p\otimes x)
\]
have no common proper nonzero real invariant subspace. At least one family varies with $p$.
\item At zero the second derivative of $\log|\det(\pi_2T_t i_2)|$ is nonnegative.
\end{enumerate}

\paragraph{Elementary readout.}
On every finite register, circuits built from this contact, independent one-site auxiliaries, permutations, operations with at most one input and one output site, discard, classical control and local readings separate states. This assumption concerns a sufficient set of detectors. The device being tested may use any allowed operation.

\paragraph{Marginal recurrence ($\mathsf R$).}
For the contact on the first two of three sites suppose that at common times $t_j\to\infty$,
\begin{equation}\label{eq:ret}
 \Delta_e T_{t_j}^{[3]}\longrightarrow \Delta_e
 \qquad(e=12,13,23),
\end{equation}
where $\Delta_e$ is reduction to the indicated pair. Relabelling covers other orders. Surjectivity on the triple suffices by compact recurrence. We invoke \eqref{eq:ret} only where indicated.

All optimizations use normalized closure. At each step one actual instrument approximates all the prescribed branches on the given finite list of reference sizes with their original weights. Compactness for each fixed type follows by bounding each branch on a basis of normalized states. A tuple can be extended to finitely many more widths along a common subsequence. Only the specified components are fixed. Finite compositions of these limits use a common approximation on all internal widths. Exact attainment in this convention need not give an exact finite circuit.

\subsection{Program, data and recovery}
Under $\mathsf F_3$, the local result \cite[Theorem~1]{qr21} gives $V=\Herm_d(\C)$ in trace coordinates, $d\ge2$. The map $i_n$ inserts every density matrix, and $\pi_n$ sends states to density matrices. A physical instrument compressed by $i$ at input and $\pi$ at output is a quantum instrument. Every quantum instrument has a physical implementation in normalized closure on these inserted inputs. The implementation projects the active input onto its visible coordinates, keeping all idle coordinates at the cut. These results use the local structure of \cite[Theorems~1, 8 and 10]{qr11}.

Let $X$ contain $n$ sites and let $P$ be an $m$-dimensional subspace of a visible program register, $2\le m\le n!$. Fix distinct permutations $\sigma_a$ of the sites. Denote their structural actions by $S_a$ and their ordinary tensor permutations on the visible data by $U_a$. A single physical channel takes the program and $X$ to a retained register $F$ and $n$ routed sites $Y$. In the optimization the retained register $F$ may have any finite size, so it can store a program and a finite classical outcome. Write $\mathcal T_a$ for its channel from $X$ to $Y$ when supplied with the independent inserted basis state $\ket a$ and with $F$ discarded.

Choose a set $J$ of input positions for which $(\sigma_a(j))_{j\in J}$ distinguishes all instructions. One position suffices for two routes, and $n-1$ suffice for any list. Give these sites $|J|$ idle partners $R$. Put
\begin{equation}\label{eq:cal}
 \epsilon_a=\sup_{z\in\Omega_{XR}}d_{\obs}\big((\mathcal T_a\otimes\id_R)z,
                                      (S_a\otimes\id_R)z\big),
 \qquad d_{\obs}(x,y)=\sup_f|f(x-y)| ,
\end{equation}
using physical binary effects in normalized closure. When we explicitly use one partner for many routes, the same one-site reference space is used in each calibration. The device including its action beside these partners is fixed throughout.

Let $\Phi$ be its quantum channel obtained by inserting the \emph{joint} visible input on $P X$ and reducing $F Y$ visibly. Set
\begin{equation}\label{eq:goal}
 U=\sum_a\ket a\bra a\otimes U_a,\qquad
 \cU=\Ad_U,\qquad
 D(\cD,\Phi)=\tfrac12\|\cD\Phi-\cU\|_\diamond .
\end{equation}
Here $\Ad_U(Z)=UZU^*$. A single quantum decoder $\cD$ may use all visible outputs. Calibration always concerns the device before decoding. The diamond norm is the stabilized induced trace norm. For differences of channels the half norm is the maximum output trace distance on an input state with a reference. Indeed the off-diagonal Hermitian dilation of an arbitrary input operator doubles both norms, and taking positive and negative parts reduces the bound to states. Convexity and Schmidt decomposition permit pure states with a finite reference of input dimension.

\begin{theorem}[One partner and two routes]\label{th:phase}
Assume $\mathsf F_3$ and elementary readout. If $\LT$ fails, exact calibration with one idle site implies
\begin{equation}\label{eq:dephase}
                        \Phi=\Phi\Delta_P ,
\end{equation}
where $\Delta_P$ dephases the program in its instruction basis. This holds for any number of distinct routes. With identical independent pure blanks on $X$, the probabilities of every physical reading of $F$ alone also lose the program phases.

For two routes assume additionally $\mathsf R$. Let $\phi_a=\arcsin\sqrt{\epsilon_a}$ and $V_*=\sin(\min\{\pi/2,\phi_1+\phi_2\})$. If $\LT$ fails then
\begin{equation}\label{eq:binary}
 \|\Phi-\Phi\Delta_P\|_\diamond\le V_*,\qquad
 D(\cD,\Phi)\ge (1-V_*)/2 .
\end{equation}
The first bound also bounds the absolute difference of a binary probability on the two programs $(\ket1\pm\ket2)/\sqrt2$ with the same data, for visible joint readings, and for any physical reading on $F$ alone on the blanks. Both bounds are sharp as functions of the allowed errors. For $h=(\epsilon_1+\epsilon_2)/2\le1/2$, $V_*\le 2\sqrt{h(1-h)}$.

In the two-route case \eqref{eq:binary} holds without $\mathsf R$ if the errors are computed with the order interval $0\le f\le u_{YR}$ in place of physical effects.
\end{theorem}

Consequently, within the stated class, $\LT$ is equivalent to the existence of exact identity and swap routes on two sites with positive contrast on identical pure blanks in a joint visible reading of $FY$ or in a physical reading of $F$ alone. Under $\mathsf R$ it is also equivalent to exceeding the indicated two-path bound at some mean error $h\le1/2$. Indeed under $\LT$ the projected quantum implementation of $U$ has the full structural action on every basis branch with any reference, and contrast one. Outside this class the real example in the introduction rules out such an inference.

\begin{theorem}[Sharp recovery with calibration budgets]\label{th:main}
Assume $\mathsf F_3$, elementary readout and $\mathsf R$, and use \eqref{eq:cal}. Under $\LT$ the minimum in \eqref{eq:goal} is zero even at exact calibration. If $\LT$ fails, the following hold.
\begin{enumerate}
\item With $\epsilon_a\le e_a\in[0,1]$ the minimum over devices and decoders is $\sin^2\theta$, where $\theta$ is the least angle in $[0,\pi/2]$ satisfying
\begin{equation}\label{eq:angle}
  \sum_a[\cos(\theta+\arcsin\sqrt{e_a})]_+^2\le1,\qquad [x]_+=\max(x,0).
\end{equation}
\item With positive weights $w_a$ summing to one, the least weighted calibration error allowing recovery error at most $t\in[0,1-1/m]$ is
\begin{equation}\label{eq:weighted}
 E_w(t)=\min_{z\in\mathcal P_m}\sum_a w_a
       \left[\sqrt{(1-t)(1-z_a)}-\sqrt{t z_a}\right]_+^2 ,
\end{equation}
where $\mathcal P_m$ is the probability simplex. A unique scalar root evaluates the interior values in Section~\ref{sec:weighted}. In particular $E_w(0)=1-\max_a w_a$.
\item For a given budget of either kind, a single test with a program entangled with a reference, with fixed pure data, witnesses the lower bound against every admissible device and decoder. For the optimal diagonal instrument constructed below, one can also witness its error without an external reference. For the weighted problem the optimum over all devices may change if the recovery test excludes such a reference. Theorem~\ref{th:ref} gives the exact criterion for any reference dimension. A dimension of $m-1$ always suffices for the two types of budget above, and this is sharp over positive weighted budgets.
\end{enumerate}
\end{theorem}

\section{How a route becomes an instrument}\label{sec:split}
\subsection{Local input}
Suppose $\LT$ fails. Fix an order on each marked pair, with the data site first. In the coordinates of \cite[Lemmas~2--4]{qr21},
\[
 V_2=\Herm_{d^2}(\C)\otimes M,\qquad
 i_2(x)=x\otimes o,\qquad \pi_2=\id\otimes v,\qquad v(o)=1.
\]
The pair record is the linear coordinate $(\Tr\otimes\id)z$ in the real space $M$. It need not be a physical register.

Under elementary readout there is a mark
\begin{equation}\label{eq:mark}
 z_*=(\alpha\otimes\alpha)\otimes h_*,\qquad
 z_0=(\alpha\otimes\alpha)\otimes o,\qquad
 \alpha=\ket0\bra0
\end{equation}
and a mathematical row $f$ with $0\le f\le u_2$, $f(z_*)=1$, $f(z_0)=0$. Both states have the same pure one-site marginals. We can choose any pure projector as $\alpha$. To locate this input, if $\pi_2L$ killed $\ker\pi_2$, pulling product effects back through the contact would preserve their span, also with spectators by conditioning. All other elementary instructions preserve the span. This would contradict readout separation in a theory failing $\LT$. Proposition~3 and Eqs.~(11)--(13) of \cite{qr22} then give a positive matrix quotient $\Pi$ with a rank-one projection $p$ orthogonal to the record support of independent inputs. A lift of $\alpha\otimes\alpha\otimes p$ gives $z_*$. Take $f(z)=\Tr[(I\otimes p)\Pi z]$. This row is zero on every independent pair. These facts use no recurrence.

Under $\mathsf R$ we use two additional results of \cite{qr22}.
\begin{enumerate}
\item Lemma~5 exchanges the visible state of an old site with a fresh one while preserving the old pair record. With a second old site it acts as the visible swap times identity on $M$ on the space $V_2\otimes V$ inserted at the fresh port. Simultaneously it is the visible swap on the inserted span with only one old site. We may project the fresh input and output. A fresh port may thus carry correlated visible data in the inserted span.
\item Lemma~8 and the matching argument following Corollary~9 give a normalized test for a pattern of marks. When each edge has marginal $z_*$ and each nonedge has marginal $z_0$, the matching is read with certainty in closure. A failed trial preserves all pair marginals. A certain positive result allows removal of both endpoints while preserving all remaining pair marginals by causality.
\end{enumerate}
Only these restrictions of the operations are needed. We do not posit a record factor on larger registers.

\subsection{A common decomposition}
\begin{lemma}[Route detector]\label{lem:split}
Under the hypotheses of Theorem~\ref{th:main} with failure of $\LT$, there exist completely positive maps from the full visible input to the full visible output satisfying
\begin{equation}\label{eq:split}
 \sum_{k=1}^m\Phi_k=\Phi,\qquad
 \Tr\Phi_a(\ket a\bra a\otimes\rho)\ge1-\epsilon_a
 \quad\text{for every data density matrix }\rho .
\end{equation}
One instrument works for all program and data inputs. On the blank data the same conclusion holds with the output replaced by the result of any fixed physical measurement of $F$ alone.
\end{lemma}
\begin{proof}
Fix common approximations on the finite list of widths needed for the calibration, storage and Choi reference. Prepare $n$ sites $B$ independently in blocks. For each $j\in J$ give $B_j$ a distinct partner $R_j$ in state $z_*$, and use $\alpha$ elsewhere. Figure~\ref{fig:mark} shows the two-route example. After discarding $R$ the bank $B$ consists of independent blanks. Insert the joint visible program and data. Transfer the visible data onto $B$ using one exchange per site, with $B_j$ old and $X_j$ fresh. Discard $X$.

\emph{Input identity.}
The device now acts on $P B$. If the partners are ignored we may discard them before the exchanges. Expand the inserted input as a real linear combination of independent one-site states, including the program register and any inserted reference. On each term the isolated exchanges put precisely the original data states on $B$. Thus the input after ignoring $R$ is the original \emph{physical} insertion. Equality of visible reductions alone would not justify applying an arbitrary device. The calculation includes program coherences by linearity.

\emph{Storage and detection.}
Keep $F$ and transfer the visible matrix of each $Y_j$ onto a fresh blank $W_j$, leaving the original site available. Ignoring the subsequent test on $YR$ gives exactly the visible output on $FW$. To see this, evaluate a product of single-site rows there. For each transfer condition first on the other output rows. The isolated swap pulls the new row back to its old site. Iterating proves equality on the spanning product rows, including joint statistics with $F$.

For basis instruction $a$, the program factors independently from the bank and its partners. Compare the actual route with $S_a$ on that input. For the ideal route each pair $(Y_{\sigma_a(j)},R_j)$ with $j\in J$, after extraction to $W$, has marginal $z_*$. Every other data--partner pair has marginal $z_0$. Indeed expand $\rho$ in products of single-site densities before the first transfer. On each term the two swaps at an endpoint insert and then remove its visible state, leaving the record fixed. Distinct initial blocks are independent on each term. This also gives the blank independent marginals within $Y$ and within $R$. The identities extend linearly. Pair order is always data first.

The matching test on $YR$ therefore identifies $a$ with certainty on the ideal route. Assign any other matching or failure history to a fixed label. When computing its error one discards $F W$. The extraction and test are then an allowed measurement after the very channels compared in \eqref{eq:cal}. This proves the probability inequalities. The entire procedure is one physical instrument. Compression to its joint visible input and output gives completely positive branches by \cite[Theorem~1]{qr21}, proving \eqref{eq:split}.

For a physical measurement on $F$ alone start directly with the marked bank, since discarding its partners leaves the requested blanks. Read $F$ in place. This measurement is disjoint from the route test, and ignoring the latter leaves the desired probabilities.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \x/\lab in {0/Identity,4.35/Exchange}{
\begin{scope}[shift={(\x,0)}]
\node at (0.95,1.58) {\lab};
\node[draw,fill=blue!5,circle,minimum size=8mm] at (0,.76) {$Y_1$};
\node[draw,fill=blue!5,circle,minimum size=8mm] at (1.9,.76) {$Y_2$};
\node[draw,fill=black!4,minimum size=8mm] at (0,-.82) {$R$};
\end{scope}}
\draw[very thick,teal!75!black] (0,.35)--(0,-.41);
\draw[very thick,teal!75!black] (5.94,.5)--(4.76,-.48);
\node[align=left,anchor=west] at (7.55,.64) {Retained visible output};
\node[draw,rounded corners=2pt,minimum height=8mm,fill=teal!5] at (9.5,-.16) {$F\quad W_1\quad W_2$};
\node[align=left] at (9.5,-.94) {available on both routes};
\end{tikzpicture}
\caption{A single mark on input 1 identifies the route even after the visible outputs have been transferred to storage. The line indicates a pair record. All three tested sites look blank individually. The partner is absent from the interference experiment.}\label{fig:mark}
\end{figure}

\subsection{Phase loss}
Let $u,v$ be unit vectors on the data and an arbitrary visible reference. For labels $a\ne b$ write $p_k,q_k$ for the branch probabilities on $\ket a u,\ket b v$. Reference identities are implicit. The trace inequalities in \eqref{eq:split} apply by taking the data marginals. In each branch collect the two lists of Kraus images as columns of $A_k,B_k$. The corresponding output block is $A_kB_k^*$, so
\begin{equation}\label{eq:hell}
 \|\Phi(\ket a\bra b\otimes uv^*)\|_1
 \le\sum_k\|A_k\|_{\rm HS}\|B_k\|_{\rm HS}
 =\sum_k\sqrt{p_k q_k}.
\end{equation}
This classical overlap also occurs in quantum measurement compatibility \cite[Propositions~1 and 2, Theorem~2]{kiukas}. At zero error the laws have disjoint supports. For two labels set $s=p_2$, $t'=q_1$ in the order $a=1,b=2$. The overlap equals
$\sin(\arcsin\sqrt{s}+\arcsin\sqrt{t'})$, hence is at most $V_*$. On a pure input $c_1\ket1u+c_2\ket2v$ the two off-diagonal terms together cost at most $2|c_1 c_2|V_*\le V_*$. This gives the diamond bound. Opposite phases average to their dephased state, so their output trace distance is bounded by the same number. A decoder cannot increase this distance. Their ideal outputs are orthogonal, proving the recovery bound by the triangle inequality. Cauchy--Schwarz applied to $(\sqrt{1-s},\sqrt{1-t'})$ and $(\sqrt{t'},\sqrt{s})$ gives the mean-error form.

For sharpness choose a binary conditional law with errors $s,t'$ equal to the tolerances if their sum is at most one. Otherwise decrease them to sum one. With entries $c_{ka}$ equal to square roots of the conditional probabilities, use the program instrument $D_k=\operatorname{diag}(c_{ka})_a$. Keep its quantum output and a classical copy of $k$ in $F$, and route by $S_k$. A correct branch gives the exact structural route on every extension, so each error is within budget. Ignoring $k$ and reading the program in the two-phase basis on blanks gives contrast $\sum_k c_{k1}c_{k2}=V_*$ for the allowed budgets. The recovery calculation below gives equality in the second bound as well. For the exact one-partner assertion and the version without $\mathsf R$ see Appendix~\ref{app:fwd}.

\paragraph{Why program insertion matters.}
The physical preparation of each program here is the specified insertion, independent of the blanks. Prescribing just the visible matrix would allow side information. In the one-colour model of \cite[Theorem~11]{qr22} use program words $\ket{00}$ and $\ket{11}$. Measure the first site in the basis, preserving the matching, route the data according to the outcome and keep both program sites as $F$. This calibrates exactly on the inserted words with any partners. Now prepare the positive superposition in the block with a program edge and the negative one in the block without it. Each has the intended visible matrix. The edge remains readable on $F$ with unit contrast in closure. This contrast comes from changing the preparation rule and is excluded by the use of the same insertion in \eqref{eq:dephase}.

\section{From the physical test to a classical optimization}\label{sec:geom}
Throughout Sections~\ref{sec:geom}--\ref{sec:exp} suppose that $\LT$ fails and the assumptions of Theorem~\ref{th:main} hold. A budget set $\cB\subset[0,1]^m$ will be nonempty, closed and downward closed in the coordinatewise order. Write $\epsilon\in\cB$ for admissibility. This includes separate bounds and a bound on a weighted mean.

\begin{proposition}[A channel retained on fixed data]\label{prop:retained}
Fix an inserted data state independent of the program. A prescribed quantum channel $\Lambda$ from the program to a visible register can be recovered under budget $\cB$ if and only if it has a completely positive decomposition
\[
 \Lambda=\sum_k\Lambda_k,\qquad
 \left(1-\Tr\Lambda_a(\ket a\bra a)\right)_{a=1}^m\in\cB .
\]
\end{proposition}
\begin{proof}
Restrict \eqref{eq:split} to the given data and compose with the decoder. Conversely realize this instrument on the program alone by the projected implementation, keeping the quantum output in $F$. Route structurally by the outcome $k$. For instruction $a$ the correct branch is exactly $S_a$ times its weight, even beside arbitrary idle partners. The remaining mass bounds the calibration error. Discarding the routed data gives $\Lambda$.
\end{proof}
This is channel--observable compatibility \cite[Proposition~7]{hm} with a constraint on diagonal probabilities. For linear budget inequalities it is a semidefinite feasibility test on Choi matrices. The proposition concerns fixed data. The recovery error in \eqref{eq:goal}, in contrast, includes arbitrary joint inputs.

\begin{theorem}[Optimal disturbance and a common test]\label{th:hull}
Let $\mathcal Q$ consist of column-stochastic $m\times m$ matrices $Q$ with $(1-Q_{aa})_a\in\cB$. Set $c_{ka}=\sqrt{Q_{ka}}$, let $c_a$ denote column $a$ of $C=(c_{ka})$, and define
\[
              H(p,Q)=\left\|\sum_a p_a c_a\right\|_2^2.
\]
Then the minimum of \eqref{eq:goal} under budget $\cB$ is
\begin{equation}\label{eq:minimax}
             1-\max_{Q\in\mathcal Q}\min_{p\in\mathcal P_m} H(p,Q).
\end{equation}
For convex $\cB$ one may interchange the extrema. In particular there is a common test depending only on the budget and the target, with a program and reference in state
\begin{equation}\label{eq:witness}
            \ket{\psi_p}=\sum_a\sqrt{p_a}\ket{a,a}.
\end{equation}
Its rejection probability after undoing the target and projecting the program and reference back onto $\ket{\psi_p}$ is at least \eqref{eq:minimax} for every admissible device and decoder on any fixed pure data.
\end{theorem}
\begin{proof}
Fix pure data and compose the branches in \eqref{eq:split} with decoding, inverse target and discard of the data. Denote the resulting program maps by $\Lambda_k$ and set $Q_{ka}=\Tr\Lambda_k(\ket a\bra a)$. They define a matrix in $\mathcal Q$. By \eqref{eq:hell} applied branchwise the projection success is bounded by
\[
 \sum_{a,b,k}p_a p_b\bra a\Lambda_k(\ket a\bra b)\ket b
 \ \le\ \sum_k\left(\sum_a p_a\sqrt{Q_{ka}}\right)^2=H(p,Q).
\]
The ideal success is one. This gives the lower bound for each device.

Given $Q$, implement the diagonal program instrument with Kraus matrices
\[
                D_k=\operatorname{diag}(c_{k1},\ldots,c_{km}).
\]
Keep the program and an orthogonal flag $k$, and perform $S_k$. The instrument can be completed outside the chosen program subspace. Its implementation on an independently supplied program has exactly the required action even when the data have other physical correlations. The decoder applies
\[
                 \sum_a\ket a\bra a\otimes U_a U_k^*
\]
conditioned on the flag and discards the flag. On joint visible inputs the controlled correction follows the actual permutation $U_k$. This identity holds on independent inserted program and data states and hence on their entire linear span. After undoing $U$ the resulting channel multiplies the program blocks by $G=C^{\mathsf T}C$, leaving the data intact.

To evaluate its diamond distance take a pure input $\sum_a\sqrt{p_a}\ket a u_a$, where each $u_a$ is a unit vector on data and reference. In the orthonormal family $\ket a u_a$ the difference of ideal and actual outputs is
\begin{equation}\label{eq:Ap}
 A_p=\operatorname{diag}(\sqrt p)(\mathbf1\mathbf1^{\mathsf T}-G)
                       \operatorname{diag}(\sqrt p).
\end{equation}
It has trace zero and at most one positive eigenvalue, being rank one minus a positive matrix. Its half trace norm is therefore its top eigenvalue. All entries are nonnegative. A maximizing unit vector $x$ may be chosen nonnegative. Put $y_a=x_a\sqrt{p_a}$ and $\ell=\sum_a y_a\le1$. If $\ell>0$,
\[
 x^{\mathsf T}A_px=\ell^2[1-H(y/\ell,Q)]
                       \le 1-\min_s H(s,Q).
\]
For $\ell=0$ the left side vanishes. Taking $p$ minimizing $H$ and $x=\sqrt p$ attains equality. The $u_a$ may all be the same, even without a reference. This proves \eqref{eq:minimax}. For the corresponding operator norm identity for Schur multipliers see \cite[Proposition~3]{yu}. 

Finally $H$ is continuous, convex in $p$ and concave in $Q$, the latter by concavity of each geometric mean $\sqrt{Q_{ka}Q_{kb}}$. Under convex budgets both domains are compact convex. The minimax theorem \cite{sion} gives a common minimizing $p$ in $\min_p\max_Q H(p,Q)$. The first calculation proves the test claim.
\end{proof}

\paragraph{Fixed measurements and fixed columns.}
For a prescribed observable, compatible channels factor through a least disturbing extension \cite[Theorem~1]{hm2}. For a diagonal observable with entries $Q_{ka}$ the flagged square-root instrument used above realizes that extension by the standard dilation $\xi\mapsto\sum_k D_k\xi\otimes\ket k$. Complementary-channel duality for optimal recovery \cite[Corollary~5]{bo} and the relation between optimal recovery fidelity and diamond error \cite{picozzi} provide another route to fixed-measurement questions. Here the original branches need not have diagonal effects. The test bounds them using just their basis probabilities. It also applies before optimizing over $Q$.

For fixed $Q$, $-\log\min_p H(p,Q)$ is the order-$1/2$ R\'enyi capacity of the classical channel with columns $Q_{\cdot a}$. Indeed at this order the information at prior $p$ is $-\log\sum_k(\sum_a p_a\sqrt{Q_{ka}})^2$. The common direction below is the square root of a R\'enyi centre \cite[Theorem~1]{nak}. The minimax step across allowed $Q$ is a separate assertion.

\subsection{Separate error allowances}
For fixed columns the square root of the minimum in \eqref{eq:minimax} is the distance of their convex hull from zero. It is positive since the columns are nonnegative unit vectors. If $v$ is the nearest point, the unit direction $r=v/\|v\|$ satisfies $r^{\mathsf T}c_a\ge\|v\|$ by differentiation along segments. For every other unit direction the smallest scalar product is at most $\|v\|$. Hence we may maximize $\min_a r^{\mathsf T}c_a$ jointly over nonnegative unit $r$ and the columns.

Let $b_a$ denote coordinate vector $a$ and $\gamma_a=\arcsin\sqrt{e_a}$. The admissible $c_a$ are within angle $\gamma_a$ of $b_a$ in the positive orthant. Their least angle to $r$ is $[\arccos r_a-\gamma_a]_+$, attained on the shorter arc from $b_a$ to $r$. For separate tolerances the columns can be chosen independently. To keep all these angles at most $\theta$ one needs and suffices to have
\[
                     r_a\ge [\cos(\theta+\gamma_a)]_+ .
\]
A nonnegative unit $r$ with these bounds exists exactly under \eqref{eq:angle}. The best hull distance is $\cos\theta$, proving the first part of Theorem~\ref{th:main}.

Perfect recovery is possible exactly when $\sum_a(1-e_a)\le1$. For two routes the positive optimal angles $\theta+\gamma_1,\theta+\gamma_2$ are complementary when $\gamma_1+\gamma_2<\pi/2$. Thus the error is $(1-\sin(\gamma_1+\gamma_2))/2$ in this range, and zero otherwise. With an exact default and second tolerance $e$ it is $(1-\sqrt e)/2$. With exact calibration of all $n!$ routes the error is $1-1/n!$. The general optimization uses the distinguishing partner set in \eqref{eq:cal}. At zero error the same value with just one partner follows from \eqref{eq:dephase} by using a uniform program entangled with a reference. The program output after decoding is then separable from that reference, giving projection probability at most $1/m$ when $m=n!$.

\section{When the instructions have different frequencies}\label{sec:weighted}
Write $t_0=1-1/m$ and $q=1-t$. Given a unit direction $r\ge0$, require every column to be at angle at most $\arcsin\sqrt t$ from it. By the same arc argument, the least error on route $a$ is
\begin{equation}\label{eq:f}
  f_t(z_a)=\left[\sqrt{q(1-z_a)}-\sqrt{t z_a}\right]_+^2,
                       \qquad z_a=r_a^2 .
\end{equation}
Indeed the largest possible coordinate at $a$ is one when $z_a\ge q$, and $\sqrt{qz_a}+\sqrt{t(1-z_a)}$ otherwise. Since recovery error at most $t$ is equivalent to achieving hull distance at least $\sqrt q$ in the optimal construction, this proves \eqref{eq:weighted}.

\begin{proposition}[Scalar solution and test weights]\label{prop:root}
For $0<t<t_0$ set $s=1-2t$. Define
\begin{equation}\label{eq:root}
 L_a=\sqrt{w_a^2-2s\lambda w_a+\lambda^2},\qquad
 z_a=\tfrac12\left(1+\frac{s w_a-\lambda}{L_a}\right).
\end{equation}
There is a unique $\lambda>0$ making $\sum_a z_a=1$. The minimizing allocation, value and common test probabilities are
\begin{align}
 e_a^*&=\tfrac12\left(1-\frac{w_a-s\lambda}{L_a}\right),
 &E_w(t)&=\tfrac12\left(1+(m-2)\lambda-\sum_a L_a\right),\label{eq:opt}\\
 p_a&=\frac{w_a/L_a}{N}, & N&=\sum_b w_b/L_b.\label{eq:p}
\end{align}
The function $E_w$ decreases continuously and strictly from $1-\max_a w_a$ to zero. For budget $e$ in this range the optimal error is the unique solution of $E_w(t)=e$, and it is zero above this range.
\end{proposition}
\begin{proof}
For $0<z<q$ we have
\[
 f_t(z)=q-sz-2\sqrt{qt}\sqrt{z(1-z)},\qquad
 f_t''(z)=\frac{\sqrt{qt}}{2[z(1-z)]^{3/2}} .
\]
The derivative tends to $-\infty$ at zero and to zero at $q$, and the function is identically zero beyond $q$. A minimizer has no zero coordinate, by moving a small mass to such a coordinate. Since $mq>1$, some coordinate is below $q$. Transferring mass to it excludes any coordinate at or above $q$. Thus all coordinates lie in the strictly convex interval, and the minimizer is unique.

Minimize $w_a f_t(z)+\lambda z$ separately on each coordinate. The derivative equation gives \eqref{eq:root} with the sign fixed by $2z-1$ having the sign of $s w_a-\lambda$. Since $d z_a/d\lambda=-2qt\,w_a^2/L_a^3$, the coordinates decrease continuously from $q$ to zero as $\lambda$ runs from zero to infinity. At this solution
\[
 \sqrt{z_a(1-z_a)}=\frac{\sqrt{qt}\,w_a}{L_a},\qquad
 w_af_t(z_a)+\lambda z_a=\tfrac12(w_a+\lambda-L_a).
\]
Substitution and summation give \eqref{eq:opt}. At $t=0$ put all mass on a largest weight, and at $t=t_0$ use $z_a=1/m$. Continuity follows by compactness. At every $t<t_0$ at least one term at the minimizer is positive and decreases strictly when $t$ increases, while the others cannot increase. This proves strict decrease.

\emph{An explicit saddle point.}
Put $r_a=\sqrt{z_a}$ and use columns
\begin{equation}\label{eq:columns}
 c_a=\sqrt q\,r+\sqrt t\,\frac{b_a-r_ar}{\sqrt{1-z_a}} .
\end{equation}
They are positive unit vectors since $0<z_a<q$. Their diagonal probabilities are $1-e_a^*$. For $p$ in \eqref{eq:p}, proportional to $r_a\sqrt{1-z_a}$, we have $\sum_a p_ac_a=\sqrt q\,r$. All columns are on the same supporting hyperplane with normal $r$. This gives the nearest point. The minimizing $p$ is unique, since cancellation of the second terms in \eqref{eq:columns} requires the vector of coefficients divided by $\sqrt{1-z_a}$ to be proportional to $r$.

To verify the test against other devices, set $v_k=\sqrt q\,r_k$ and $g_{ka}=p_av_k/c_{ka}$. For any competing column-stochastic $Q$, weighted Cauchy--Schwarz in each row gives
\begin{equation}\label{eq:tangent}
 H(p,Q)\le \sum_{k,a}g_{ka}Q_{ka}
  =q+\frac{\sum_a w_a(1-Q_{aa})-E_w(t)}{N\lambda}.
\end{equation}
Indeed equality in the inequality holds at $Q_{ka}=c_{ka}^2$. Within column $a$ the off-diagonal coefficients have a common value. Subtracting the diagonal coefficient gives
\[
 p_a\frac{\sqrt{qt}}{\sqrt{e_a^*(1-e_a^*)}}
 =p_a\frac{L_a}{\lambda}=\frac{w_a}{N\lambda},
\]
using \eqref{eq:columns} and $e_a^*(1-e_a^*)=qt\lambda^2/L_a^2$ from \eqref{eq:opt}. This proves the equality in \eqref{eq:tangent} and the common test claim at the stated budget. At zero budget the uniform test suffices, and at zero optimal disturbance the lower bound is trivial.
\end{proof}

\paragraph{Uniform and binary cases.}
For equal weights symmetry gives $z_a=1/m$ and equal errors. Inverting \eqref{eq:f} gives the minimum recovery error
\begin{equation}\label{eq:sym}
  1-\frac{(\sqrt{1-e}+\sqrt{(m-1)e})^2}{m},
               \qquad 0\le e\le 1-1/m.
\end{equation}
The same expression holds with separate equal allowances. This is the symmetric frontier in \cite[Theorem~4]{hw} in half diamond units. Indeed after the route reduction one can average the corrected program instrument over diagonal phases and simultaneous permutations of labels. Convexity prevents disturbance from increasing. The diagonal error averaged over basis states is unchanged. The resulting diagonal observable has common correct probability $1-h$ and off-diagonal probabilities $h/(m-1)$, so its worst total variation error is $h$. This explains why replacing the uniform average by the symmetric worst case leaves the value unchanged.

Figure~\ref{fig:curve} compares two choices of weights. For two routes one can minimize the weighted error at fixed $t$ directly. The two allowance angles must sum to at least $\gamma=\arcsin(1-2t)$, so minimize $w_1\sin^2 x+w_2\sin^2(\gamma-x)$ for $0\le x\le\gamma$. Maximizing the associated cosine sum gives the modulus of $w_1+w_2e^{2i\gamma}$, whose argument lies between $0$ and $2\gamma$ when the sum is nonzero. Thus
\begin{equation}\label{eq:two}
 t(e)=\tfrac12\left(1-\sqrt{\frac{e(1-e)}{w_1w_2}}\right)
 \quad (0\le e\le\min_a w_a),\qquad t(e)=0\text{ thereafter}.
\end{equation}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=19.5cm,y=8.1cm,font=\small]
\foreach \v in {0.1,0.2,0.3,0.4,0.5}{
 \draw[gray!22] (\v,0)--(\v,.5);
 \draw[gray!22] (0,\v)--(.5,\v);
 \node[below] at (\v,0){$\v$};
 \node[left] at (0,\v){$\v$};}
\draw[->] (0,0)--(.525,0);
\draw[->] (0,0)--(0,.54);
\node[below left] at (0,0){$0$};
\node[below] at (.25,-.048){Weighted calibration allowance $e$};
\node[rotate=90] at (-.043,.25){Optimal recovery error};
\draw[thick,blue!55!black] plot coordinates {(0.0000000,0.5000000)
(0.0062500,0.4211905)
(0.0125000,0.3888976)
(0.0187500,0.3643592)
(0.0250000,0.3438751)
(0.0312500,0.3260074)
(0.0375000,0.3100164)
(0.0437500,0.2954616)
(0.0500000,0.2820551)
(0.0562500,0.2695961)
(0.0625000,0.2579385)
(0.0687500,0.2469715)
(0.0750000,0.2366087)
(0.0812500,0.2267813)
(0.0875000,0.2174336)
(0.0937500,0.2085194)
(0.1000000,0.2000000)
(0.1062500,0.1918427)
(0.1125000,0.1840194)
(0.1187500,0.1765059)
(0.1250000,0.1692811)
(0.1312500,0.1623264)
(0.1375000,0.1556256)
(0.1437500,0.1491639)
(0.1500000,0.1429286)
(0.1562500,0.1369078)
(0.1625000,0.1310911)
(0.1687500,0.1254690)
(0.1750000,0.1200329)
(0.1812500,0.1147748)
(0.1875000,0.1096876)
(0.1937500,0.1047647)
(0.2000000,0.1000000)
(0.2062500,0.0953879)
(0.2125000,0.0909233)
(0.2187500,0.0866014)
(0.2250000,0.0824177)
(0.2312500,0.0783681)
(0.2375000,0.0744489)
(0.2437500,0.0706564)
(0.2500000,0.0669873)
(0.2562500,0.0634385)
(0.2625000,0.0600071)
(0.2687500,0.0566904)
(0.2750000,0.0534857)
(0.2812500,0.0503908)
(0.2875000,0.0474033)
(0.2937500,0.0445212)
(0.3000000,0.0417424)
(0.3062500,0.0390651)
(0.3125000,0.0364876)
(0.3187500,0.0340081)
(0.3250000,0.0316252)
(0.3312500,0.0293372)
(0.3375000,0.0271430)
(0.3437500,0.0250411)
(0.3500000,0.0230304)
(0.3562500,0.0211097)
(0.3625000,0.0192779)
(0.3687500,0.0175340)
(0.3750000,0.0158771)
(0.3812500,0.0143062)
(0.3875000,0.0128206)
(0.3937500,0.0114195)
(0.4000000,0.0101021)
(0.4062500,0.0088677)
(0.4125000,0.0077158)
(0.4187500,0.0066457)
(0.4250000,0.0056570)
(0.4312500,0.0047491)
(0.4375000,0.0039216)
(0.4437500,0.0031741)
(0.4500000,0.0025063)
(0.4562500,0.0019177)
(0.4625000,0.0014082)
(0.4687500,0.0009775)
(0.4750000,0.0006254)
(0.4812500,0.0003517)
(0.4875000,0.0001563)
(0.4937500,0.0000391)
(0.5000000,0.0000000)};
\draw[very thick,densely dashed,teal!78!black] plot coordinates {(0.0000000,0.5000000)
(0.0012500,0.4411113)
(0.0025000,0.4167709)
(0.0037500,0.3981295)
(0.0050000,0.3824439)
(0.0062500,0.3686508)
(0.0075000,0.3562047)
(0.0087500,0.3447812)
(0.0100000,0.3341688)
(0.0112500,0.3242205)
(0.0125000,0.3148293)
(0.0137500,0.3059143)
(0.0150000,0.2974126)
(0.0162500,0.2892742)
(0.0175000,0.2814584)
(0.0187500,0.2739319)
(0.0200000,0.2666667)
(0.0212500,0.2596389)
(0.0225000,0.2528285)
(0.0237500,0.2462178)
(0.0250000,0.2397918)
(0.0262500,0.2335369)
(0.0275000,0.2274414)
(0.0287500,0.2214949)
(0.0300000,0.2156880)
(0.0312500,0.2100123)
(0.0325000,0.2044602)
(0.0337500,0.1990250)
(0.0350000,0.1937004)
(0.0362500,0.1884807)
(0.0375000,0.1833607)
(0.0387500,0.1783358)
(0.0400000,0.1734014)
(0.0412500,0.1685535)
(0.0425000,0.1637885)
(0.0437500,0.1591027)
(0.0450000,0.1544931)
(0.0462500,0.1499566)
(0.0475000,0.1454904)
(0.0487500,0.1410918)
(0.0500000,0.1367584)
(0.0512500,0.1324880)
(0.0525000,0.1282782)
(0.0537500,0.1241272)
(0.0550000,0.1200329)
(0.0562500,0.1159936)
(0.0575000,0.1120075)
(0.0587500,0.1080730)
(0.0600000,0.1041886)
(0.0612500,0.1003528)
(0.0625000,0.0965642)
(0.0637500,0.0928216)
(0.0650000,0.0891236)
(0.0662500,0.0854690)
(0.0675000,0.0818568)
(0.0687500,0.0782858)
(0.0700000,0.0747550)
(0.0712500,0.0712634)
(0.0725000,0.0678100)
(0.0737500,0.0643940)
(0.0750000,0.0610144)
(0.0762500,0.0576705)
(0.0775000,0.0543614)
(0.0787500,0.0510864)
(0.0800000,0.0478447)
(0.0812500,0.0446356)
(0.0825000,0.0414584)
(0.0837500,0.0383125)
(0.0850000,0.0351972)
(0.0862500,0.0321119)
(0.0875000,0.0290561)
(0.0887500,0.0260291)
(0.0900000,0.0230304)
(0.0912500,0.0200595)
(0.0925000,0.0171159)
(0.0937500,0.0141990)
(0.0950000,0.0113084)
(0.0962500,0.0084437)
(0.0975000,0.0056043)
(0.0987500,0.0027899)
(0.1000000,0.0000000)} -- (.5,0);
\draw[thick,blue!55!black] (.245,.425)--(.285,.425);
\node[anchor=west] at (.29,.425) {$w=(0.5,0.5)$};
\draw[very thick,densely dashed,teal!78!black] (.245,.35)--(.285,.35);
\node[anchor=west] at (.29,.35) {$w=(0.9,0.1)$};
\end{tikzpicture}
\caption{Optimal recovery for two routes from \eqref{eq:two}. At allowance $0.1$ the equal-weight error is $0.2$, whereas the more frequent route alone suffices for perfect visible recovery under weights $(0.9,0.1)$.}\label{fig:curve}
\end{figure}

\paragraph{Three routes.}
For $w=(0.6,0.3,0.1)$ and $t=1/3$, the root is $\lambda\simeq0.16850444$ and $E_w(t)\simeq0.07305963$. The optimal errors and test weights are
\[
\begin{array}{c@{\qquad}ccc}
\toprule
 a&1&2&3\\\midrule
 e_a^*&0.020059&0.081074&0.367018\\
 p_a&0.392715&0.382271&0.225013\\\bottomrule
\end{array}
\]
The rarest instruction receives the largest tolerance. Its optimal test weight is more than twice its calibration weight.

\paragraph{A discrimination interpretation.}
Let a sender choose any $m$ states $\rho_a$ with prior $w_a$ and a common unit vector $r$ satisfying $\bra r\rho_a\ket r\ge 1-t$ for every $a$. Allow any finite dimension and any decoding POVM $(M_k)$. The smallest mean probability of a wrong guess is exactly $E_w(t)$ for $0\le t\le t_0$. This is the pointwise vacuum constraint of \cite[Eq.~(2)]{ppt}. Their Eq.~(7) gives success for uniform priors. To see the general assertion put $Q_{ka}=\Tr M_k\rho_a$ and $z_k=\bra r M_k\ket r$. Then
\[
 \sqrt{1-t}\le\|\sqrt{\rho_a}\,r\|
 \le \sum_k\|\sqrt{\rho_a}\sqrt{M_k}\|_{\rm HS}\|\sqrt{M_k}\,r\|
 =\sum_k\sqrt{Q_{ka}z_k}.
\]
The angle bound \eqref{eq:f} applies. Conversely use the positive square-root columns as pure states, the direction $(\sqrt{z_k})_k$ as the common vector and the coordinate measurement. A fixed vacuum is obtained by a joint unitary rotation. For two labels the value is the Helstrom error for pure states of overlap $1-2t$ \cite[Eq.~(12)]{bc}.

\section{What must be tested?}\label{sec:exp}

\subsection{One marked calibration input}
Computing the supremum in \eqref{eq:cal} can be much harder than observing a specific route error. The optimum admits a second formulation. Use the single marked bank of Lemma~\ref{lem:split} with visible blanks, omitting its input transfer. Fix the extraction and matching measurement there, assigning every outcome to a label. For basis program $a$, call the probability of a wrong label $\eta_a$.

\begin{proposition}[Fixed calibration suffices for the frontier]\label{prop:fixed}
Replacing $\epsilon$ by $\eta$ leaves the minimum \eqref{eq:minimax} unchanged for every budget set considered there.
\end{proposition}
\begin{proof}
Use the marked bank directly with the independently inserted program, omitting the input transfer. Ignoring its partners then supplies exactly the blank input to the device. The output transfer and detector give an instrument for that input, with $1-Q_{aa}=\eta_a$ in the projection test of Theorem~\ref{th:hull}. This proves its lower bound with $\eta$. For the diagonal construction every structural route $k$ produces exactly the corresponding matching, so $\eta_a=1-Q_{aa}$ for its design matrix. The ideal test and the construction give $\eta_a\le\epsilon_a\le 1-Q_{aa}$, proving attainment.
\end{proof}

This proposition is for the diamond optimum. It does not identify the two errors for an individual device. After the intended permutation, reset the visible outputs to blanks while preserving their pair records, using \cite[Lemma~6]{qr22}. The detector then succeeds on every marked blank calibration, but a visible input orthogonal to the blank at one site witnesses $\epsilon_a=1$. The fixed calibration presupposes a choice of the marks in a theory failing $\LT$. For the characterization of $\LT$ in Theorem~\ref{th:phase} we retain the independent operational specification \eqref{eq:cal}.

There is also a finite test for the error of this detector \emph{uniformly} in the inserted data. Use each product of $n$ members of a fixed one-site basis of $d^2$ density matrices in the input transfer. Retain the preparation label. For each $a$ the probabilities determine the effect $E_a$ defined by
\[
        \Tr E_a\rho=\Tr\Phi_a(\ket a\bra a\otimes\rho).
\]
These $d^{2n}$ product settings span. The detector's worst error is $\lambda_{\max}(I-E_a)$. This also gives \eqref{eq:split} with this error in place of $\epsilon_a$, using the original number $|J|$ of partners. All these statements concern probabilities. Finite settings alone do not certify exact equality from finitely many samples.

\subsection{A finite external reference}\label{sec:limited}
Calibration partners and a reference for testing recovery play different roles. Leave the partners in \eqref{eq:cal} unchanged. Write $d_X=d^n$ and use a quantum test reference of dimension $h\ge1$. Define
\begin{equation}\label{eq:limited}
 D_h(\cD,\Phi)=\max_{\rho_{PXH}}\tfrac12
 \big\|[(\cD\Phi-\cU)\otimes\id_H](\rho_{PXH})\big\|_1,\qquad H=\C^h .
\end{equation}
Here $\rho_{PXH}$ ranges over density matrices. For $h=1$ the program may still be entangled with the data. Denote the minimum over admissible devices and decoders by $\tau_h(\cB)$ and the minimum for the diamond test by $\tau_\infty(\cB)$. We compare the two \emph{optimized} errors. The question differs from determining the ancillary dimension needed to distinguish a fixed pair of channels \cite{pw}.

Fix $w_a>0$ with $\sum_a w_a=1$, $0<t<t_0$ and the weighted budget $\sum_a w_a\epsilon_a\le E_w(t)$. Write $v_a=\sqrt q\,r_a$ and use $p,C$ from \eqref{eq:p} and \eqref{eq:columns}. Define
\[
         \beta_a=\frac{v_a}{c_{aa}}
          =\frac{\sqrt{qz_a}}{\sqrt{qz_a}+\sqrt{t(1-z_a)}} .
\]
Let $\mathcal O_h$ be the convex hull of the arrays
\[
             \big(|\langle u_b,u_a\rangle|^2\big)_{b\ne a},
                   \qquad u_1,\ldots,u_m\in\C^h,\quad \|u_a\|=1.
\]
We keep both orders of a pair. The set is compact, and each point is a finite mixture.

\begin{theorem}[Reference size]\label{th:ref}
Under the assumptions of this section the following are equivalent.
\begin{enumerate}
\item $\tau_h(\cB)=\tau_\infty(\cB)=t$ for the weighted budget just specified.
\item Some $W\in\mathcal O_h$ satisfies
\begin{equation}\label{eq:ref}
                  \frac{p_b}{d_X}W_{ba}\le\beta_a
                      \qquad(a\ne b).
\end{equation}
\end{enumerate}
When \eqref{eq:ref} fails there is an admissible device and decoder with $D_h<t$. With no external reference the criterion reduces to $\beta_a\ge\max_{b\ne a}p_b/d_X$ for every $a$. At the two endpoint budgets $\tau_1=\tau_\infty$.

For any fixed list of $m$ distinct routes, $h=m-1$ suffices for all positive weights and budgets. This is the smallest such positive integer. For each such list with $m\ge3$ and fixed finite $d_X$, there are positive weights and an interior budget for which $\tau_{m-2}<\tau_\infty$.
\end{theorem}

The proof is in Appendix~\ref{app:ref}. It also gives a finite-dimensional variational formula for $\tau_h$ below the threshold. In particular, the Schur construction in Theorem~\ref{th:hull} still has an unreferenced worst input. The smaller values of $\tau_h$ arise because a competing decoder can change the output instruction. The dimension statement counts the Hilbert space used in the test. A physical register can contain this space as a subspace.

A common test as in Theorem~\ref{th:hull} has a different quantifier. Given any \emph{single} announced unreferenced input, a decoder can discard the entire output and prepare the ideal output for that input. This leaves calibration unchanged. A positive uniform bound without a reference can instead use an ensemble of tests with the setting withheld from the decoder, as in Appendix~\ref{app:ref}.

\paragraph{A strict gap with rational parameters.}
Take three different permutations on three two-level sites, so $d_X=8$. The one-colour theory in \cite[Theorem~11]{qr22} supplies such an instance. Set
\[
 t=\frac{17}{48},\qquad w=\frac{(115,115,3)}{233},\qquad
 \lambda=\frac{135}{932}.
\]
Direct substitution in Proposition~\ref{prop:root} gives
\[
 z=\frac{(527,527,2)}{1056},\quad p=\frac{(23,23,2)}{48},\quad
 e^*=\frac{(31,31,850)}{1408},\quad E_w(t)=\frac{55}{1864}.
\]
Since $\beta_3=1/18<23/384=p_1/8$, it follows that $\tau_1<\tau_2=\tau_\infty=17/48$. The decoder in Appendix~\ref{app:ref} moves a small fraction of the third diagonal component to label 1. The right derivative of the maximand at each original maximizer, per unit fraction, is $c_{33}^2p_3(\beta_3-p_1/8)=-155/2162688$. Equation~\eqref{eq:finite} specifies $\tau_1$ itself. Its closed form remains open.

\section{Scope and reproducibility}
The essential operational condition is that a route be checked on correlations with idle sites using the same apparatus that is later tested on phases. If calibration were confined to visible inputs and visible outputs, the projected controlled permutation would pass and retain full coherence even when $\LT$ fails. A single partner is enough for exact pairwise phase loss. Our noisy many-route proof instead uses a joint identifying set. We leave open the sharp noisy bound for fewer partners. The phase conclusion covers all visible joint measurements and physical readings on $F$ alone as specified. An arbitrary physical joint reading of hidden output records is outside that claim.

\paragraph{Why elementary readout matters.}
For a counterexample without this hypothesis give each site a visible $\C^d$ and a hidden $\C^r$, $d,r\ge2$. Use density matrices invariant under the simultaneous action of the same $V\in U(r)$ on every hidden factor. Allow instruments of covariant quantum branches, with their usual actions on spectators. Independent preparations and discard respect the symmetry. Invariant effects separate invariant states, and the one-site hidden state is forced to be $I_r/r$ independently of the visible factor. Local tomography fails, as normalized symmetric and antisymmetric hidden projectors on two sites give identical product statistics at fixed visible input.

Take the contact to be the partial swap $\exp(-it\SW)$ on the visible factors alone. The slopes are commutators $x\mapsto-i[p,x]$, irreducible by simplicity of $\mathfrak{su}(d)$, the curvature is zero and the dynamics is periodic. Yet pulling visible effects back through elementary circuits gives only operators with identity on hidden factors. For a one-site branch this follows from covariance and irreducibility of the hidden representation, and the contact acts only visibly. In contrast the visible instruction can coherently control a swap of both entire data sites by a covariant unitary. It calibrates exactly. On independent identical visible pure blanks the interference factor is
$\Tr[\SW_r(I_r/r\otimes I_r/r)]=1/r$, where $\SW_r$ swaps the hidden factors. Thus the readout hypothesis cannot simply be dropped even with reversible placements.

\paragraph{Reproducibility.}
The accompanying Python program checks the weighted solution against a search over simplex faces, the three-route examples and the weak-probe amplitude in Appendix~\ref{app:fwd}. It enumerates finite phase and row ensembles for Appendix~\ref{app:ref}, tests complex reference vectors and checks a four-route dimension obstruction. These finite checks do not establish operational implementability or replace the proofs.

\paragraph{AI use disclosure.}
ChatGPT (OpenAI) assisted with mathematical development, including the local transfer argument, weighted optimization and finite-reference theorems, and with literature searches, simulated referee checks, numerical tests, drafting and \LaTeX{} preparation.

\paragraph{Funding.}
This work was supported by the National Natural Science Foundation of China (Grant No.~12571003).

\appendix
\section{One idle partner without marginal recurrence}\label{app:fwd}

We prove the remaining parts of Theorem~\ref{th:phase}. Assume only $\mathsf F_3$ and elementary readout. Set
\[
 d_{\rm B}(x,y)=\sup_{0\le f\le u}|f(x-y)|.
\]
The order interval is mathematical. We do not assume that a member is available as a normalized measurement. At zero observed error the compared states agree, since physical effects separate them. The order-interval error then vanishes as well.

\subsection{A transfer at a single cut}
\begin{lemma}[Positive transfer]\label{lem:positive}
Let $S$ be an old site, with or without a second old site $R$. Let $X$ be an inserted fresh port. On the span $V_{SR}\otimes V_X$ there is a simultaneous limit of commonly rescaled operations on $SX$ acting by visible exchange of $S,X$ with identity on the old record. On the isolated $SX$ input the full limiting map can be taken to be $i_2\Ad_{\SW}\pi_2$, where $\SW$ is the Hilbert space swap. The limit admits positive, mass-preserving extensions to any prescribed finite list of spectator sizes.
\end{lemma}
\begin{proof}
Only the old pair needs record coordinates. Use the compressed probe pulse of \cite[Lemma~4 and proof of Theorem~5]{qr21}, also stated in \cite[Input~1]{qr22}. With a fresh probe $Q$, repeatedly projecting $Q$ between short contacts implements on the inserted span the visible unitary $\exp(-i\tau H)$ on $SQ$ and the factor $\exp(\tau B)$ on the old record. The derivative calculation there uses \cite[Lemma~4 and Eq.~(20)]{qr11}. The exponential follows by taking powers of the projected first-order expansion on the cut. It is simultaneous for $S$ and $SR$ and $H$ has a nonzero interaction part. The derivative uses at most three sites.

Choose orthogonal probe vectors $\ket0,\ket1$ such that
\[
              K=-i(I\otimes\bra1)H(I\otimes\ket0)
\]
is nonscalar. Otherwise the off-diagonal probe blocks in all bases are scalar, and superpositions show that the diagonal differences are scalar as well. This would exclude the interaction. Choose finitely many one-site unitaries $V_l$ so that $I$ and $K_l=V_l^* K V_l$, $1\le l\le h$, span all complex $d\times d$ matrices. Indeed the conjugates of the nonzero traceless part span $\mathfrak{sl}_d(\C)$ by simplicity, after differentiating the unitary action and complexifying. Write
\begin{equation}\label{eq:weak}
                \SW=I\otimes B_0+\sum_{l=1}^h K_l\otimes B_l .
\end{equation}

Project $X$ first by the projected identity. Use a separate probe $Q_l$ in $\ket0$ for each of $h$ successive pulses of duration $\tau$. Conjugate pulse $l$ on the old site by $V_l$ at input and $V_l^*$ at output, using the simultaneous rescaled local congruences of \cite[Lemma~2]{qr21}. On the inserted span of $X$ and all probes the all-zero output amplitude of the visible unitary product is $I+O(\tau)$. The amplitude with just probe $l$ in $\ket1$ and all others in $\ket0$ is $\tau K_l+O(\tau^2)$. The common record factor tends to identity. To verify the calculation in the presence of the other fresh ports, first take independent settings on those ports and extend by linearity on their tensor span. The cut for each successive pulse remains of this form. This uses interchange and makes no continuity assertion at the enlarged width.

Write $\ket{1_l}$ for the single excitation and $\ket{\mathbf0}$ for the probe vacuum. On $X$ and the probes use the projected instrument with one Kraus matrix
\[
        \frac{\tau B_0\otimes\bra{\mathbf0}
                   +\sum_l B_l\otimes\bra{1_l}}{c},
            \qquad c=\sum_{l=0}^h\|B_l\|_{\rm op}.
\]
It is a contraction for $0<\tau\le1$ and can be completed to a quantum instrument. Its output is the new $X$. The projected implementation acts on the cut with the entire old register as spectator. The net visible amplitude is $\tau\SW/c+O(\tau^2)$ by \eqref{eq:weak}. Multiplying the branch map by $c^2/\tau^2$ gives, on the cut,
\[
                  \Ad_{\SW+O(\tau)}\otimes e^{h\tau B}.
\] For each fixed $\tau$ the preceding limiting operations, including earlier rescalings, can be approximated jointly with error $o(\tau^2)$ before this last multiplication. Thus the desired cut map is in the closure of common positive multiples of events. The first projection on $X$ gives the claimed isolated action also on inputs outside the inserted span.

For clarity, the required extensions do not follow from positivity of an arbitrary extension of a given map. For each actual rescaled branch $A$ and idle register $E$, causality gives
\[
              u_{SX E} A^{[E]}=(u_{SX}A)\Delta_{SX},
\]
where the reduction discards $E$. The isolated mass rows converge to $u_{SX}$. On a basis of normalized extended inputs, positivity and compactness therefore bound the full output vectors. This also justifies passing to finite spectator lists for the intermediate rescaled instructions with bounded isolated masses. A common subsequence for the final branch gives positive mass-preserving maps and the prescribed cut restrictions. No lower bound on the physical success weight is asserted.
\end{proof}

\subsection{A two-label decomposition}
Fix two labels, numbered 1 and 2, and a site $j$ with different images. Mark a blank site $S$ to one idle partner $R$. Transfer the data at $j$ into $S$ by Lemma~\ref{lem:positive} and discard the former site. Keep the other data sites. On discarding $R$ this gives precisely the original inserted input, by expansion in independent settings and the isolated transfer identity. For a basis program the prepared data and partner constitute a normalized physical state by positivity and mass preservation. The independent program factors from it. Thus calibration applies even though preparation of this state in the proof used rescaling.

After the device, transfer only the visible site $Y_{\sigma_1(j)}$ to a new blank by Lemma~\ref{lem:positive}. On the original site and $R$ evaluate the rows $f,u_2-f$ of \eqref{eq:mark}. For ideal route 1 the pair has returned to $z_*$. For route 2 the tested output came from a different input and the tested pair has state $z_0$. Both assertions follow on product data and extend by linearity. The transfer followed by discarding the new site and using the row gives an order-interval effect on the original candidate pair, since the map with the blank supplied is positive and mass preserving. Thus only the two errors in $d_{\rm B}$ on this marginal are needed.

We justify the resulting complete positivity with care. Supply a maximally entangled visible state of the two-level program and all data with an isomorphic reference, by joint insertion. Embed the reference of dimension $2d^n$ isometrically in a sufficiently large visible register. After the transfers and the device, evaluate one of the two mathematical rows on the tested pair and keep the visible matrix of all remaining outputs, including the reference. To see positivity, evaluate any positive operator on these visible factors, scaled to be at most identity. Its projected quantum effect is available by \cite[Theorem~1]{qr21}. Apply it first, leaving a positive conditional substate on the tested pair, on which either mathematical row is nonnegative. For example, for the full state $\omega$ after transfer, an effect $E$ on the remaining visible outputs with reference, and its projected implementation $J(E)$, the matrix $C_f$ is specified by
\[
              \Tr(E C_f)= f\big[(\id\otimes J(E))\omega\big]\ge0 .
\]
Extending by linearity defines a positive matrix, and the same construction works with $u_2-f$.

These two matrices give normalized Choi matrices on the embedded reference. More explicitly let $N=2d^n$ and let $W:\C^N\to\mathcal H_{\rm ref}$ be the chosen isometry. Denote the linear input--output map using row $f$ by $\Lambda_f$. Then
\[
 C_f=\frac1N\sum_{\mu,\nu=1}^N\Lambda_f(\ket\mu\bra\nu)
                       \otimes W\ket\mu\bra\nu W^* .
\]
Indeed physical destructive effects span the dual of the pair, so the mathematical row is a signed combination of them. Interchange and independent insertion prove the identity on product Hermitian coordinates before complex linear extension. Compression by $I\otimes W^*$ now gives the ordinary positive Choi matrix, and likewise for the other row.

Adding the rows discards the tested pair. The remaining visible output equals the original one, with the transferred site in its new position, as follows by conditioning on product rows on the other outputs. Hence the two completely positive maps sum to the restriction of $\Phi$ and have the calibrated diagonal trace bounds. These maps are a mathematical decomposition. We do not claim a normalized physical implementation of the two branches.

Apply \eqref{eq:hell} on each two-label subspace. At exact calibration every off-diagonal block vanishes, which proves \eqref{eq:dephase}. For two routes the same argument proves \eqref{eq:binary} with the stated order-interval errors. The diagonal program construction uses only projected instruments and classical structural permutations. It attains the bounds also in this metric. For a physical reading of $F$ alone on the blanks, leave the routed systems in place and condition first on each outcome on $F$. Applying the two rows to the candidate pair gives positive functionals on the program, with the same sum and trace bounds. This finishes the proof of Theorem~\ref{th:phase}.

\paragraph{Observable calibration at finite accuracy.}
Supplying a new blank in state $\alpha$, transferring to it and discarding it defines a map $R_\alpha$ on the old pair. On $V_2$ the cut identity gives
\[
  (\Tr\otimes\id_M)R_\alpha=\Tr\otimes\id_M,\qquad f R_\alpha=f .
\]
The second identity follows because the quotient in \cite[Proposition~3]{qr22} has the form $\Pi=\id\otimes\rho$, so $f$ depends only on the record. Thus both the Choi test and a physical reading on $F$ alone use the same pair row for the calibration bound. Expand $f=\sum_i a_i b_i$ in physical binary effects on that pair. Then $|f(x-y)|\le K d_{\obs}(x,y)$ with $K=\sum_i|a_i|$. Reduction to the tested pair is physical, so one can use $\min(1,K\epsilon_a)$ in both two-route inequalities, without $\mathsf R$. This is an upper estimate from one expansion. We have no theory-independent estimate of $K$ under the forward assumptions alone.

\section{Recovery with a bounded reference}\label{app:ref}

This appendix proves Theorem~\ref{th:ref}. We eliminate the device from the optimization. The data dimension enters only through a factor $1/d_X$. This also gives an exact characterization of the smaller optimum when the two errors differ.

\subsection{An optimization with two nonnegative matrices}
For any budget set of Section~\ref{sec:geom} choose nonnegative $m\times m$ matrices $C=(c_{ka})$ and $L=(L_{ba})$ satisfying
\begin{equation}\label{eq:admiss}
 L_{aa}=0,\qquad
 \sum_k c_{ka}^2+\sum_{b\ne a}L_{ba}=1,\qquad
 \left(\sum_{k\ne a}c_{ka}^2\right)_a\in\cB .
\end{equation}
Here $k$ denotes a route guess and $b$ a recovered instruction. Unlike the columns in Theorem~\ref{th:hull}, these columns of $C$ may have norm less than one. For $x=(x_a)_a,y=(y_a)_a$ with entries in $\C^h$ and $\|x\|^2=\sum_a\|x_a\|^2=1$, $\|y\|=1$, put $s_a=|\langle y_a,x_a\rangle|$. Define
\begin{equation}\label{eq:finite}
 \mathcal F_h(C,L)=\max_{x,y}
 \left\{s^{\mathsf T}(\mathbf1\mathbf1^{\mathsf T}-C^{\mathsf T}C)s
      -\frac1{d_X}\sum_{a\ne b} L_{ba}|\langle y_b,x_a\rangle|^2\right\}.
\end{equation}

\begin{proposition}[Exact finite-reference formula]\label{prop:finite}
$\tau_h(\cB)$ is the minimum of \eqref{eq:finite} over \eqref{eq:admiss}. If $\cB$ is convex the outer minimization is convex in $(c_{ka}^2,L_{ba})$.
\end{proposition}
\begin{proof}
\emph{Lower bound from any device.}
Apply the decoder and undo the target on each branch of Lemma~\ref{lem:split}. Write $K_{kl,ba}$ for block $ba$ of Kraus matrix $l$ of corrected branch $k$. Put
\[
 H_{kb|a}=\frac1{d_X}\sum_l\|K_{kl,ba}\|_{\rm HS}^2,\quad
 Q_{ka}=\sum_b H_{kb|a},\quad
 c_{ka}=\sqrt{H_{ka|a}},\quad L_{ba}=\sum_k H_{kb|a}\quad(b\ne a).
\]
Set $L_{aa}=0$. The conditional law $Q$ arises on maximally mixed data, so $(1-Q_{aa})_a\in\cB$. Consequently \eqref{eq:admiss} holds by downward closure.

Rephase each $y_a$ to make $\langle y_a,x_a\rangle=s_a$. Choose independent uniform basis vectors $e_a$ of the data, with replacement, and multiply them by independent uniform cube roots of unity. For each setting use the input and test vector
\[
       \xi=\sum_a\ket a e_a x_a,\qquad
       \zeta=\sum_b\ket b e_b y_b ,
\]
with tensor products understood. The ideal probability of the projection onto $\zeta$ is $(\sum_a s_a)^2$. The actual probability, averaged over the settings, is at most
\begin{equation}\label{eq:random}
 \sum_k\left(\sum_a s_a\sqrt{H_{ka|a}}\right)^2+
               \frac1{d_X}\sum_{a\ne b}L_{ba}|\langle y_b,x_a\rangle|^2 .
\end{equation}
Indeed expand $\sum_{kl}|\langle\zeta,(K_{kl}\otimes I_H)\xi\rangle|^2$. The phases separate each ordered transition $a\to b$ with $b\ne a$ from the diagonal and every other transition, including its reverse. For $a\ne b$ the mean of $|\langle e_b,K e_a\rangle|^2$ is $\|K\|_{\rm HS}^2/d_X^2$. On a diagonal block the mean is at most $\|K\|_{\rm HS}^2/d_X$. Use the triangle inequality in the joint squared-mean norm over settings and Kraus index on the diagonal terms. Thus some input gives at least the difference between the ideal probability and \eqref{eq:random} as a trace distance. Maximizing proves the lower bound.

\emph{Construction.}
For each $k$ use the diagonal Kraus operator with entries $c_{ka}$ and guess $k$. Add branches $\sqrt{L_{ba}}\ket b\bra a$ with guess $a$, keeping a separate classical flag for each branch. This is a normalized program instrument by \eqref{eq:admiss}. Apply the structural permutation indicated by the guess. Its calibration error on $a$ is at most $\sum_{k\ne a}c_{ka}^2$. In the decoder undo the guessed visible route. On the additional branches replace the data by $I_{d_X}/d_X$. Then forget the flags and apply the target. In the corrected frame the main part multiplies the program blocks by $G=C^{\mathsf T}C$, and the additional maps are
\[
 Z\ \longmapsto\ L_{ba}\Tr(Z_{aa})\,\ket b\bra b\otimes I_{d_X}/d_X .
\]
The reference is untouched.

\emph{Why entanglement between data and reference does not enlarge \eqref{eq:finite}.}
By convexity use a pure input. For the optimal test it suffices to project onto a unit vector, since a pure projector minus a positive matrix has at most one positive eigenvalue. Expand the input and test in the program basis as $\sum_a\ket a X_a$ and $\sum_a\ket a Y_a$, with $X_a,Y_a\in\C^{d_X}\otimes H$. Write $X_{ai},Y_{ai}$ for their rows in a fixed data basis. Put $M=\mathbf1\mathbf1^{\mathsf T}-G$. All its entries are nonnegative. With $s'_a=|\langle Y_a,X_a\rangle|$ the probability difference is at most
\[
 (s')^{\mathsf T}M s'
  -\frac1{d_X}\sum_{a\ne b}L_{ba}\sum_{i,j}|\langle Y_{bj},X_{ai}\rangle|^2 .
\]
We took absolute values in the first term and traced the data on the additional branches in the second.

Independently for each $a$ choose a data index $i_a$ with probabilities $\pi_{ai}=\|X_{ai}\|^2/\|X_a\|^2$ when $X_a\ne0$, and uniformly otherwise. Set $x_a=X_{a i_a}/\sqrt{\pi_{a i_a}}$ and $y_a=Y_{a i_a}/\sqrt{\pi_{a i_a}}$. Then $\|x\|=1$ identically and $\mathbb E\|y\|^2\le1$. For $s_a=|\langle y_a,x_a\rangle|$, we have $\mathbb E s_a\ge s'_a$ by the triangle inequality and $\mathbb E s_a^2\ge(s'_a)^2$. Independence across labels gives an expected first term at least $(s')^{\mathsf T}M s'$. Since $a\ne b$, the mean of $|\langle y_b,x_a\rangle|^2$ is the corresponding double sum over $i,j$ with zero-probability rows omitted. Thus the expected penalty can only decrease. By homogeneity the sampled expression is at most $\|y\|^2\mathcal F_h(C,L)$, also for $y=0$. The maximum in \eqref{eq:finite} is nonnegative by taking both vectors supported on a common instruction. Taking expectations proves the upper bound.

The feasible set is compact and the objective is continuous. For fixed $x,y$ the negative geometric means in the first term give convexity in the squared entries. The remaining terms are affine. Taking a maximum preserves convexity.
\end{proof}

\subsection{Which overlaps suffice?}
\begin{proof}[Proof of the criterion in Theorem~\ref{th:ref}]
Reserve $C,p,v$ for the optimal diamond construction at the interior weighted budget. Write $g_{ka}=p_a v_k/c_{ka}$ as in \eqref{eq:tangent}. Suppose first that \eqref{eq:ref} holds. For any competing matrices $B=(b_{ka}),L$ in \eqref{eq:admiss} take $x_a=y_a=\sqrt{p_a}u_a$, mixing tuples according to $W$. Then $s=p$. Rowwise Cauchy--Schwarz, using $v_k=\sum_a p_ac_{ka}$, gives
\[
 \|Bp\|^2+\frac1{d_X}\sum_{a\ne b}L_{ba}p_a p_b W_{ba}
 \le \sum_{ka}g_{ka}b_{ka}^2+\sum_{a\ne b}g_{aa}L_{ba}
 \le q .
\]
For the last inequality use \eqref{eq:tangent} with the column-stochastic matrix obtained by adding $\sum_{b\ne a}L_{ba}$ to the diagonal of $(b_{ka}^2)$ in column $a$. Thus \eqref{eq:finite} is at least $1-q=t$. The diamond construction gives the reverse inequality.

Conversely suppose \eqref{eq:ref} is infeasible. The compact convex set of vectors $(\beta_a-p_b W_{ba}/d_X)_{b\ne a}$ is disjoint from the closed nonnegative orthant. Strict separation gives nonnegative numbers $\ell_{ba}$ such that
\begin{equation}\label{eq:sep}
 \max_{W\in\mathcal O_h}\sum_{a\ne b}\ell_{ba}p_a
                 (\beta_a-p_bW_{ba}/d_X)<0 .
\end{equation}
Indeed a separating vector must be nonnegative to have finite infimum on the orthant, and $p_a>0$ permits the displayed parametrization.

Take $L_{ba}(\delta)=\delta\ell_{ba}$ for $b\ne a$ and replace $c_{aa}$ by
$\sqrt{c_{aa}^2-\delta\sum_{b\ne a}\ell_{ba}}$ without changing other entries. For small $\delta\ge0$ this leaves \eqref{eq:admiss} and the weighted allowance unchanged. Equivalently one can implement the change in the decoder of the original diagonal instrument. On outcome $a$ split off the fractions $\delta\ell_{ba}/c_{aa}^2$ of component $a$, replacing the instruction by $b$ and the data by the maximally mixed state. The surviving component is attenuated in amplitude by the square root of the remaining fraction. This version keeps the physical device itself fixed.

At $\delta=0$ the first term of \eqref{eq:finite} is at most $(\sum_a s_a)^2t\le t$ by Theorem~\ref{th:hull}. Equality requires $\sum_a s_a=1$ and $s=p$, by uniqueness in Proposition~\ref{prop:root}. Equality in both Cauchy--Schwarz steps in $\sum_a|\langle y_a,x_a\rangle|\le\sum_a\|y_a\|\|x_a\|\le1$ gives $x_a=\sqrt{p_a}u_a$ and $y_a$ equal to $x_a$ up to phase. At each such maximizer the right derivative of the expression in braces in \eqref{eq:finite} is
\[
        \sum_{a\ne b}\ell_{ba}p_a
          \left(\frac{v_a}{c_{aa}}-\frac{p_b}{d_X}
                                   |\langle u_b,u_a\rangle|^2\right).
\]
It is uniformly negative by \eqref{eq:sep}. The derivative is jointly continuous for small $\delta$ since all starting diagonal entries are positive. Thus it stays uniformly negative on a neighbourhood of the compact maximizing set. On the compact complement the initial value is uniformly below $t$ and remains so by continuity. This proves $\tau_h<t$. For $h=1$ all overlaps equal one. When the weighted calibration allowance is zero the columns in \eqref{eq:admiss} are diagonal. Taking $x_a=y_a=u/\sqrt m$ with a common unit vector $u$, the two subtracted terms total at most $1/m$. This gives $t_0$, while the perfect-recovery endpoint is immediate.
\end{proof}

\subsection{A sharp dimension independent of the data size}
\begin{proof}[Proof of the dimension assertion]
Order the coordinates so that $z_1\ge z_2\ge\cdots\ge z_m$. Let $b_j'=\sqrt{z_j(1-z_j)}$. Then $p_1\ge p_2$ because the sign of $(b_1')^2-(b_2')^2$ is that of $(z_1-z_2)(1-z_1-z_2)$. Moreover
\[
 \frac{1-p_1}{p_1}=\frac{\sum_{j\ge2} b'_j}{b'_1}
 \ge \sqrt{\frac{1-z_1}{z_1}}\sqrt{\frac{1-z_2}{z_2}}
 >\sqrt{\frac{t}{q}}\sqrt{\frac{1-z_2}{z_2}}
 =\frac{1-\beta_2}{\beta_2}.
\]
The first inequality uses $b'_j=z_j\sqrt{(1-z_j)/z_j}$ and the strict inequality uses $z_1<q$. Thus $\beta_1\ge\beta_2>p_1$. Assign the first two labels the same unit vector and give every other label its own orthogonal direction. This realizes \eqref{eq:ref} in dimension $m-1$.

For necessity take $m\ge3$, $t=1/2$, $z_j=\delta^{j-2}$ for $j\ge3$, and $z_1=z_2=(1-\sum_{j\ge3}z_j)/2$. For small positive $\delta$ all $0<z_j<1/2$. Take positive weights proportional to $2\sqrt{z_j(1-z_j)}/(1-2z_j)$. By \eqref{eq:root} this gives exactly the prescribed $z$. For each $2\le b<a\le m$ we have $\beta_a/p_b=O_m(\sqrt{\delta})$ because $p_b\propto\sqrt{z_b(1-z_b)}$ and $z_a/z_b=O(\delta)$. Thus \eqref{eq:ref} would force every off-diagonal overlap among the last $m-1$ vectors to tend to zero at fixed $d_X$.

For $M=m-1$ unit vectors in dimension $h$, their Gram matrix $G'$ has trace $M$ and rank at most $h$. Hence the ordered off-diagonal sum of squared overlaps is at least $M^2/h-M$ by Cauchy--Schwarz on the eigenvalues, the elementary Welch bound \cite{welch}. This inequality survives convex mixing and is strictly positive for $h=m-2$. For all sufficiently small $\delta$ this contradicts \eqref{eq:ref}. The smallest possible dimension for $m=2$ is already one.
\end{proof}

For example, take four permutations on three qubits, $d_X=8$, and $\delta=10^{-4}$ in the preceding construction. Substitution gives $p_2>0.49$, $p_3>0.0098$, $\beta_3<0.01$ and $\beta_4<0.0001$. By symmetry of $W$ the ordered sum on labels $2,3,4$ would be at most
\[
  16\left((\beta_3+\beta_4)/p_2+\beta_4/p_3\right)<1/2 .
\]
In two dimensions the Welch lower bound is $3/2$. Thus $\tau_2<\tau_3=1/2$ even though the smaller test already permits an entangled reference.

\begin{corollary}[General calibration sets]\label{cor:all}
For every budget set of Section~\ref{sec:geom} we have $\tau_{m-1}(\cB)=\tau_\infty(\cB)$.
\end{corollary}
\begin{proof}
It suffices to check boxes of separate upper bounds $e_a$, since every such budget set is the union of the boxes below its points. First suppose all $e_a>0$ and $t=\sin^2\theta>0$ in \eqref{eq:angle}. Put $z_a=[\cos(\theta+\arcsin\sqrt{e_a})]_+^2$. At the least positive angle the constraint is tight by continuity, so $\sum_a z_a=1$. Restrict to the $s$ labels with $z_a>0$. Here $0<z_a<1-t$ and $e_a=f_t(z_a)$, so $s\ge2$ and $0<t<1-1/s$. On this subset choose weights proportional to $-1/f'_t(z_a)$. They are positive and make $z$ the minimizer in \eqref{eq:weighted}, by strict convexity on the active interval and the first-order equations. Thus the restricted budget implies the weighted bound at $E_w(t)$.

Any full device restricts to those program inputs with the same calibration partners. Following its decoder one can project the output onto the restricted program space and replace the complementary outcome with a fixed state inside it. This quantum channel fixes the ideal outputs and cannot increase the error. The weighted result on the subset therefore gives the lower bound $t$ already with $s-1\le m-1$ reference dimensions. Monotonicity in the reference size and the full diamond upper bound give equality. The case $t=0$ is immediate. For zero tolerances first enlarge them to small positive values and decrease them to zero. The optimal angles converge to the desired value by continuity of the constraint and minimality of the limiting feasible angle.
\end{proof}

\end{document}